\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Aff}{\mathrm{Aff}}
\newcommand{\MP}{\mathrm{MP}}
\newcommand{\ReLU}{\mathrm{ReLU}}
\newcommand{\sgn}{\mathrm{sgn}}

\title[Exact Scalar ReLU Complexity of Min-Plus Matrix Multiplication]{Exact Scalar ReLU Circuit Complexity of Min-Plus Matrix Multiplication via Star Elimination}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}

\date{January 3, 2027}

\begin{document}

\begin{abstract}
We determine the exact minimum number of scalar ReLU gates $[s]_+ = \max(0, s)$ required by an arbitrary real-weight feedforward circuit---with unrestricted depth, biases, fanout, skip connections, and affine readouts---to compute small and structured instances of min-plus matrix multiplication $\mathrm{MP}_{m,p,q}$ exactly on all of $\mathbb{R}^{mp + pq}$. Introducing a star-elimination calculus combining directional tangents, homogenization, shift-invariant projection, and ray sign tests, we prove five exact theorems: (1)~exact additivity $C_{\mathrm{ReLU}}(G, A) = \sum_{e}(|A_e| - 1)$ on every $2$-degenerate bipartite output graph, yielding $C_{\mathrm{ReLU}}(\mathrm{MP}_{2,p,q}) = 2q(p - 1)$ and $C_{\mathrm{ReLU}}(\mathrm{MP}_{3,3,3} \setminus \{e\}) = 16$; (2)~$C_{\mathrm{ReLU}}(\mathrm{MP}_{m,2,q}) = mq$ for all $m, q \ge 1$ via quotient dimension modulo affine functions, contrasting with the poly-Bernoulli region count $B_m^{(-q)}$; (3)~the sharp mixed $3 \times 3$ thresholds $C_{\mathrm{ReLU}}(B_{22}) = 13$ and $C_{\mathrm{ReLU}}(B_{23}) = 15$; (4)~the exact $3 \times 3 \times 3$ complexity $C_{\mathrm{ReLU}}(\mathrm{MP}_{3,3,3}) = 18$, closing the $17$-gate case via a single-scalar square obstruction; and (5)~the exact positive-cone support complexity $k(m, n) = \min\{mn,\; m + n + \min(m, n) - 1\}$ for single-label binary minima, achieved by an explicit folded circuit with $k(3, 3) = 8$.
\end{abstract}

\maketitle

\section{Introduction}

The tropical (min-plus) matrix product $\MP_{m,p,q} : \R^{m \times p} \times \R^{p \times q} \to \R^{m \times q}$,
\[
  (\MP_{m,p,q}(A, B))_{i,j} = \min_{a \in \{1,\dots,p\}} (A_{ia} + B_{aj}),
\]
is a canonical benchmark in algebraic and tropical complexity. In the \emph{monotone} $(\min, +)$ circuit model, Kerr~\cite{Kerr1970} and Jukna~\cite{Jukna2023} prove that $\MP_{m,p,q}$ requires exactly $mq(p - 1)$ binary $\min$ gates (matching naive pairwise evaluation), while stressing that allowing subtraction destroys monotone lower-bound methods. Because $\min(u, v) = u - [u - v]_+$ and $[s]_+ = \max(0, s) = -\min(0, -s)$, an arbitrary real-weight feedforward circuit of scalar $\ReLU$ gates (with unrestricted depth, arbitrary real weights, biases, fanout, skip connections, and affine readouts) is algebraically equivalent to a non-monotone $(\min, +, -)$ straight-line program with real scalar multiplication.

Neighboring models highlight the difficulty of exact gate-count lower bounds in the non-monotone scalar $\ReLU$ regime. Adaptive linear decision trees for min-plus products achieve subcubic depth $\tilde{O}(n^2 \log^2 n)$ via inference dimension~\cite{KLM2018}, but converting an adaptive decision tree of depth $D$ into a non-adaptive straight-line $\ReLU$ circuit blows up the gate count exponentially in $D$. Conversely, the rapidly growing theory of exact continuous piecewise-linear (CPWL) expressivity of $\ReLU$ neural networks---from the depth lower-bound program of Hertrich, Basu, Di~Summa, and Skutella~\cite{HBDS2023} and convex-difference decomposition polyhedra of Brandenburg, Grillo, and Hertrich~\cite{BGH2024} to exact rational linear-algebra constructions for two-layer $\max_n$ representations by Rue\ss{} et~al.~\cite{Ruess2026}---focuses primarily on layer depth and single-output maxima $\max_n$, leaving exact total scalar $\ReLU$ gate counts for multi-output matrix products $\MP_{m,p,q}$ wide open.

In this paper, we establish a self-contained \emph{star-elimination calculus} for non-monotone scalar $\ReLU$ circuits computing bipartite min-plus systems and determine the exact scalar $\ReLU$ gate complexity across all $2$-degenerate output graphs, all $p = 2$ binary products, the sharp mixed $3 \times 3$ grids $B_{22}$ and $B_{23}$, and the full $3 \times 3 \times 3$ product $\MP_{3,3,3}$, together with the exact positive-cone support complexity for single-label binary minima.

\subsection{Main Results and Reader's Guide}

Table~\ref{tab:main-results} summarizes our five main theorems and explicitly separates pure hand-checkable mathematical proofs from the companion finite bookkeeping checks in Section~\ref{sec:verification}. Every theorem in Sections~\ref{sec:model}--\ref{sec:cone} is proved completely by hand; the standalone Python verifier checks all finite combinatorial case splits, strict integer/rational witnesses, the explicit folded circuit, and induction arithmetic.

\begin{table}[ht]
\centering
\caption{Summary of exact scalar $\ReLU$ complexity and positive-cone support theorems.}
\label{tab:main-results}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.22\textwidth} >{\raggedright\arraybackslash}p{0.37\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} @{}}
\toprule
Result & Exact Complexity Statement & Proof Method \& Checks \\
\midrule
Theorem~\ref{thm:2degen} (\S\ref{sec:2degen}) &
$C_{\ReLU}(G, A) = \sum_{e \in E}(|A_e| - 1)$ on every $2$-degenerate bipartite graph; $C_{\ReLU}(\MP_{2,p,q}) = 2q(p - 1)$; $C_{\ReLU}(\MP_{3,3,3} \setminus \{e\}) = 16$ &
Hand proof (star tangent + sign bound + vertex obstruction); Check~A ($512$ masks of $K_{3,3}$) \\
\addlinespace[4pt]
Theorem~\ref{thm:binary} (\S\ref{sec:2degen}) &
$C_{\ReLU}(\MP_{m,2,q}) = mq$ for all $m, q \ge 1$; region count $\mathcal{R}(\MP_{m,2,q}) = B_m^{(-q)}$ &
Hand proof ($C^0 / \Aff$ quotient dimension); Check~F (poly-Bernoulli spot checks) \\
\addlinespace[4pt]
Prop.~\ref{prop:mp232-alt} (\S\ref{sec:2degen}) &
Alternative proof of $C_{\ReLU}(\MP_{2,3,2}) = 8$ &
Hand proof (6D backward elimination, $34 > 2^5$); Check~B ($75 + 612$ integer witnesses) \\
\addlinespace[4pt]
Lem.~\ref{lem:rect}, Thm.~\ref{thm:six-ternary} (\S\ref{sec:mixed33}) &
$C_{\ReLU}(B_{22}) = 13$, $C_{\ReLU}(B_{23}) = 15$, and $C_{\ReLU}(\MP_{3,3,3}) \ge 17$ &
Hand proof (single-label rank test, residuals, $3$D cube vs.\ $2$ scalars); Checks~C, D, E \\
\addlinespace[4pt]
Theorem~\ref{thm:mp333} (\S\ref{sec:mp333}) &
$C_{\ReLU}(\MP_{3,3,3}) = 18$ (exact additivity; no $17$-gate circuit exists) &
Hand proof (no singleton in $B_{22}$, later-$Y_i$ square, $M + \lambda L$, $3$-label conflict); Checks~C, D, E \\
\addlinespace[4pt]
Theorem~\ref{thm:cone} (\S\ref{sec:cone}) &
$k(m, n) = \min\{mn,\; m + n + \min(m, n) - 1\}$ for all $m, n \ge 1$ ($k(3,3) = 8$) &
Hand proof (folded circuit + star-tangent cone induction); Check~F ($15{,}625$ inputs, $4{,}948$ pairs) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reader's guide.} Section~\ref{sec:model} sets up the scalar $\ReLU$ DAG model, proves homogenization and shift-invariant projection (including inherited invariance across iterated tangents without reprojection), and establishes the star-elimination calculus (Tangent Bound, Sign Bound, Compatibility, Singleton Conflict, Vertex Obstruction, and Singleton Transport). Section~\ref{sec:2degen} proves Theorems~\ref{thm:2degen} and~\ref{thm:binary}, connects binary region counts to poly-Bernoulli numbers, and presents the compact backward-elimination proof of $C_{\ReLU}(\MP_{2,3,2}) = 8$ as a self-contained warmup. Section~\ref{sec:mixed33} introduces the single-label restriction $X_a$ and proves the Rank Test, the Exact Rectangle Lemma ($B_{22} = 13$), and Theorem~\ref{thm:six-ternary} ($B_{23} = 15$), yielding $C_{\ReLU}(\MP_{3,3,3}) \ge 17$. Section~\ref{sec:mp333} closes the $17$-gate gap and proves Theorem~\ref{thm:mp333} ($C_{\ReLU}(\MP_{3,3,3}) = 18$). Section~\ref{sec:cone} shifts to the single-label positive-cone support problem (with unlimited gates outside the cone) and proves Theorem~\ref{thm:cone}. Section~\ref{sec:verification} documents the standalone verifier, scope limits, and AI-assisted cross-audit provenance.

\paragraph{Scope boundary.} Throughout the paper, the bipartite graph and label sets are fixed and exact evaluation is required on the entire real input space. Our results do not address approximate $\ReLU$ circuits, restricted input domains, adaptive decision trees, or the asymptotic exponent of $n \times n \times n$ min-plus multiplication. For general $m, p, q \ge 3$, selecting a $3 \times 3$ output subgrid and taking a tangent retaining three labels gives $C_{\ReLU}(\MP_{m,p,q}) \ge 18$, while the general upper bound remains $mq(p - 1)$.

\section{Model, Normalization, and Star-Elimination Calculus}\label{sec:model}

\subsection{Bipartite Min-Plus Instances and Scalar ReLU Circuits}

Let $G = (\mathcal{I} \sqcup \mathcal{J}, E)$ be a finite bipartite graph with row vertices $\mathcal{I}$, column vertices $\mathcal{J}$, and edge set $E \subseteq \mathcal{I} \times \mathcal{J}$. Fix a finite label set $\mathcal{L}$, and assign to each edge $e = ij \in E$ a nonempty subset $A_e \subseteq \mathcal{L}$. The input space is $X = \R^{(\mathcal{I} \sqcup \mathcal{J}) \times \mathcal{L}}$, with independent real coordinates $x_{ua}$ for each vertex $u \in \mathcal{I} \sqcup \mathcal{J}$ and label $a \in \mathcal{L}$. The target map $f = (f_e)_{e \in E} : X \to \R^E$ is defined by
\[
  f_e(x) = \min_{a \in A_e}(x_{ia} + x_{ja}) \qquad (e = ij \in E).
\]
When $G = K_{m,q}$ and $A_e = \{1, \dots, p\}$ for every edge, $f$ is the min-plus matrix product $\MP_{m,p,q}$.

An edge $e$ with $|A_e| = 1$ has an affine output and may be dropped without changing circuit cost. Call an edge $e \in E$ \emph{active} if $|A_e| \ge 2$, and define the \emph{target weight}
\[
  W(G, A) = \sum_{e \in E}(|A_e| - 1).
\]
A \emph{scalar $\ReLU$ circuit} of size $r$ is a finite feedforward DAG with $r$ nonlinear gates indexed in topological order $g = 1, \dots, r$. Each gate $g$ has preactivation and post-$\ReLU$ output
\[
  z_g(x) = \ell_g(x) + b_g + \sum_{k < g} c_{gk} h_k(x), \qquad h_g(x) = [z_g(x)]_+ = \max(0, z_g(x)),
\]
where $\ell_g : X \to \R$ is linear and $b_g, c_{gk} \in \R$ are arbitrary real constants. Each output coordinate $e \in E$ is computed by an arbitrary affine readout
\[
  \widehat{f}_e(x) = \ell^{\mathrm{out}}_e(x) + b^{\mathrm{out}}_e + \sum_{g=1}^r w_{eg} h_g(x).
\]
Let $C_{\ReLU}(G, A)$ denote the minimum size $r$ of a scalar $\ReLU$ circuit satisfying $\widehat{f}(x) = f(x)$ for all $x \in X$. Using $\min(u, v) = u - [u - v]_+$ repeatedly on each edge shows $C_{\ReLU}(G, A) \le W(G, A)$.

\subsection{Homogenization, Shift Projection, and Inherited Invariance}

Let $\mathcal{D} \subseteq X$ be the linear subspace of \emph{edge-constant shifts}:
\[
  \mathcal{D} = \bigl\{\delta \in X : \forall \text{ active } e = ij,\; \exists\, c_e(\delta) \in \R \text{ such that } \delta_{ia} + \delta_{ja} = c_e(\delta) \ \forall a \in A_e\bigr\}.
\]
For every $\delta \in \mathcal{D}$ and active $e \in E$, $f_e(x + \delta) = f_e(x) + c_e(\delta)$ where $c_e : \mathcal{D} \to \R$ is linear. For each vertex $u \in \mathcal{I} \sqcup \mathcal{J}$ and label $a \in \mathcal{L}$, write $v_{ua} \in X$ for the unit basis vector increasing $x_{ua}$ by $1$, and call $v_{ua}$ a \emph{positive star direction} (or simply a \emph{star}). Its \emph{degree} $d(v_{ua})$ is the number of active edges incident to $u$ whose label set contains $a$. A star is \emph{used} if $d(v_{ua}) > 0$ and \emph{unused} if $d(v_{ua}) = 0$.

\begin{lemma}[Normalization and inherited invariance]\label{lem:norm}
Let a scalar $\ReLU$ circuit of size $r$ compute $f$ on $X$.
\begin{enumerate}
\item \emph{(Homogenization and $\mathcal{D}$-projection.)} There exists a positively homogeneous circuit of size at most $r$ (zero biases $b_g = b^{\mathrm{out}}_e = 0$) computing $f$ on $X$ in which every gate preactivation $z_g$ is invariant under translation by $\mathcal{D}$, i.e., $z_g(x + \delta) = z_g(x)$ for all $x \in X$ and $\delta \in \mathcal{D}$. In particular:
\begin{itemize}
\item every unused star lies in $\mathcal{D}$, and for every vertex $u$, $\sum_{a \in \mathcal{L}} v_{ua} \in \mathcal{D}$ (hence also $\sum_{a : d(v_{ua}) > 0} v_{ua} \in \mathcal{D}$);
\item for every label $a \in \mathcal{L}$, the row-minus-column shift $\Delta_a = \sum_{i \in \mathcal{I}} v_{ia} - \sum_{j \in \mathcal{J}} v_{ja}$ lies in $\mathcal{D}$.
\end{itemize}
\item \emph{(Directional tangents without reprojection.)} For any positively homogeneous circuit $C$ of size $r$ and any direction $v \in X$, define its \emph{support} $S(v) = \{g \in \{1,\dots,r\} : z_g(v) \neq 0\}$. Taking the one-sided directional derivative
\[
  C^{(v)}(x) = \lim_{\varepsilon \to 0^+} \frac{C(v + \varepsilon x) - C(v)}{\varepsilon}
\]
produces a positively homogeneous circuit of size $r - |S(v)|$ (retaining the raw coordinates $X$ and gate ordering) whose surviving gates are $\{1,\dots,r\} \setminus S(v)$. Moreover:
\begin{itemize}
\item if every gate of $C$ is $\mathcal{D}_0$-invariant for a subspace $\mathcal{D}_0 \subseteq X$, then every surviving gate of $C^{(v)}$ remains $\mathcal{D}_0$-invariant;
\item every surviving gate preactivation $z_g^{(v)}$ ($g \notin S(v)$) satisfies $z_g^{(v)}(x + t v) = z_g^{(v)}(x)$ for all $x \in X$ and $t \in \R$.
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), because $f$ is positively homogeneous of degree~$1$, $f(x) = \lim_{\varepsilon \to 0^+} \varepsilon^{-1}(C(\varepsilon x) - C(0))$. For each fixed $x$, every preactivation $z_g(\varepsilon x)$ is piecewise-affine in $\varepsilon$, hence affine on $(0, \varepsilon_0(x))$. Differentiating at $0$ replaces gates with $z_g(0) > 0$ by linear wires, deletes gates with $z_g(0) < 0$, and leaves gates with $z_g(0) = 0$ as zero-bias homogeneous $\ReLU$s, never increasing gate count. Next choose a linear projection $\pi : X \to X$ with $\ker\pi = \mathcal{D}$, precompose all gates with $\pi$, and add the linear correction $x \mapsto c_e(x - \pi(x))$ to readout $e$. Since $G$ is bipartite (no self-loops), $\sum_{a \in \mathcal{L}} v_{ua}$ shifts all scores on edges incident to $u$ by $+1$ and non-incident edges by $0$, so it lies in $\mathcal{D}$; unused stars and $\Delta_a$ shift all active scores by $0$, so they lie in $\mathcal{D}$.

For~(2), at $v + \varepsilon x$ ($\varepsilon \to 0^+$), every gate $g \in S(v)$ has $z_g(v) \neq 0$ and differentiates to a linear wire (if $z_g(v) > 0$) or zero (if $z_g(v) < 0$), which can be substituted linearly into later gates and readouts, leaving $r - |S(v)|$ surviving homogeneous $\ReLU$ gates indexed in the original order. $\mathcal{D}_0$-invariance is preserved immediately by differentiating $z_g(v + \varepsilon(x + \delta)) = z_g(v + \varepsilon x)$. Finally, for any positively homogeneous preactivation $z_g$ and any $t \in \R$, taking $\varepsilon > 0$ small enough that $1 + \varepsilon t > 0$ gives
\[
  \frac{z_g(v + \varepsilon(x + t v)) - z_g(v)}{\varepsilon}
  = (1 + \varepsilon t)\,\frac{z_g\bigl(v + \frac{\varepsilon}{1 + \varepsilon t} x\bigr) - z_g(v)}{\varepsilon} + t z_g(v)
  \xrightarrow{\varepsilon \to 0^+} z_g^{(v)}(x) + t z_g(v).
\]
For every surviving gate $g \notin S(v)$, $z_g(v) = 0$, so $z_g^{(v)}(x + t v) = z_g^{(v)}(x)$ identically on $X$.
\end{proof}

We apply normalization (1) once at the start of an argument and retain the original raw coordinates $X$ and gate ordering across all subsequent iterated tangents, relying solely on the inherited invariances of Lemma~\ref{lem:norm}(2) without ever reprojecting onto a new complement. Note that the target directional derivative $f_e^{(v)}(x) = \min_{a \in \arg\min_{A_e}(v_{ia} + v_{ja})}(x_{ia} + x_{ja})$ retains exactly the minimizing labels at $v$ (up to affine outputs); in particular:
\begin{itemize}
\item at a positive star $v = v_{ua}$ ($d(v) > 0$), label $a$ has score $+1 > 0$ on all $d(v)$ incident active edges containing $a$ and is deleted from their label sets, dropping the target weight by $d(v)$;
\item at a negative star $-v = -v_{ua}$, label $a$ has score $-1 < 0$ (unique strict winner) on those $d(v)$ edges, turning all $d(v)$ affected outputs affine and dropping the target weight by $\sum_{e \ni u,\, a \in A_e}(|A_e| - 1)$.
\end{itemize}

\subsection{The Star-Elimination Calculus}

Fix a positively homogeneous circuit of size $r$ computing $(G, A)$ (possibly up to affine readout shifts after prior tangents).

\begin{lemma}[Tangent Bound]\label{lem:tangent}
For any positive star $v = v_{ua}$ with $d(v) > 0$, we have $|S(v)| \ge 1$. Furthermore, if the child instance obtained by deleting label $a$ from all edges incident to $u$ requires at least $W - d(v) - b$ scalar $\ReLU$ gates, then
\begin{equation}\label{eq:tangent-bound}
  |S(v)| \le d(v) + b - (W - r).
\end{equation}
\end{lemma}

\begin{proof}
If $S(v) = \emptyset$, then $z_g(v) = 0$ for all $g$, so by topological induction $z_g(t v) = 0$ and $h_g(t v) = 0$ for all $t \in \R$ (using homogeneity on $t \ge 0$ and $z_g(-v) = -\ell_g(v) = -z_g(v) = 0$ inductively on $t \le 0$). Thus every output is affine along the line $\R v$, contradicting that an affected edge $e \ni u$ with $a \in A_e$ bends at $t = 0$. The upper bound~\eqref{eq:tangent-bound} follows from Lemma~\ref{lem:norm}(2): the tangent circuit $C^{(v)}$ has $r - |S(v)| \ge W - d(v) - b$ gates.
\end{proof}

\begin{lemma}[Sign Bound and Compatibility]\label{lem:sign}
Let $v \in X$ be any direction and $x \in X$ any point.
\begin{enumerate}
\item \emph{(Sign Bound.)} If $z_g(x) z_g(v) \ge 0$ for every $g \in S(v)$, then for every gate $g \in \{1,\dots,r\}$ and every $t \ge 0$,
\[
  z_g(x + t v) = z_g(x) + t z_g(v) \qquad \text{and} \qquad h_g(x + t v) = h_g(x) + t h_g(v).
\]
Consequently, every output is affine along the ray $\{x + t v : t \ge 0\}$. In particular, when $v = v_{ua}$ is a positive star, label $a$ cannot be the unique strict minimizer at $x$ in any active edge incident to $u$.
\item \emph{(Compatibility.)} If two directions $v, w \in X$ have no opposite signs on shared support gates (i.e., $z_g(v) z_g(w) \ge 0$ for all $g \in S(v) \cap S(w)$), then the support of $w$ in the tangent circuit $C^{(v)}$ satisfies
\[
  S^{(v)}(w) = S(w) \setminus S(v).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), induct in topological order on $g$. Given $h_k(x + t v) = h_k(x) + t h_k(v)$ for all $k < g$, linearity of $z_g$ in $(x, h_{<g})$ yields $z_g(x + t v) = z_g(x) + t z_g(v)$. Since $t \ge 0$ and either $z_g(v) = 0$ or $z_g(x) z_g(v) \ge 0$, both summands have compatible signs (or one is zero), so $[z_g(x) + t z_g(v)]_+ = [z_g(x)]_+ + t [z_g(v)]_+$. Hence every affine readout is affine in $t \ge 0$. If $v = v_{ua}$ and $a$ were the unique strict minimizer at $x$ on some active edge $e \ni u$, then raising $x_{ua}$ by $t > 0$ would eventually force $a$ to lose to another label in $A_e$, creating a strict bend along $\{x + t v : t \ge 0\}$, a contradiction.

For~(2), the hypothesis $z_g(v) z_g(w) \ge 0$ holds for every $g \in S(v)$ (automatically when $g \notin S(w)$ since $z_g(w) = 0$). Applying~(1) at basepoint $w$ along ray $v$ with step $s = 1/\varepsilon > 0$ and multiplying by $\varepsilon > 0$ gives $z_g(v + \varepsilon w) = z_g(v) + \varepsilon z_g(w)$ for all $\varepsilon > 0$. Differentiating at $\varepsilon = 0^+$ for every surviving gate $g \notin S(v)$ gives $z_g^{(v)}(w) = z_g(w)$, hence $S^{(v)}(w) = S(w) \setminus S(v)$.
\end{proof}

Call a star $v$ a \emph{singleton} if $|S(v)| = 1$. Lemma~\ref{lem:sign} yields two immediate structural obstructions used throughout the paper.

\begin{corollary}[Singleton Conflict and Vertex Obstruction]\label{cor:obstructions}
In a positively homogeneous circuit computing $(G, A)$:
\begin{enumerate}
\item \emph{(Singleton Conflict.)} Suppose two positive stars $v_1 = v_{u_1 a_1}$ and $v_2 = v_{u_2 a_2}$ share the same singleton support $S(v_1) = S(v_2) = \{g\}$ with opposite signs $z_g(v_1) z_g(v_2) < 0$. Then there is no input $x \in X$ at which $a_1$ wins strictly on an active edge incident to $u_1$ and $a_2$ wins strictly on an active edge incident to $u_2$. In particular, $v_1$ and $v_2$ cannot have two distinct active incident edges $e_1 \neq e_2$ (with $a_1 \in A_{e_1}$, $a_2 \in A_{e_2}$).
\item \emph{(Vertex Obstruction.)} Assume the circuit is $\mathcal{D}$-invariant. At any vertex $u \in \mathcal{I} \sqcup \mathcal{J}$ where every used star $v_{ua}$ satisfies $d(v_{ua}) \ge 2$, the supports $S(v_{ua})$ of the used stars at $u$ cannot all be singletons.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(1), every $x \in X$ satisfies either $z_g(x) z_g(v_1) \ge 0$ or $z_g(x) z_g(v_2) \ge 0$, so Lemma~\ref{lem:sign}(1) rules out simultaneous strict wins. Yet for any two distinct edges $e_1 \neq e_2$ of a bipartite graph, the score functionals $x_{i_1 a_1} + x_{j_1 a_1}$ and $x_{i_2 a_2} + x_{j_2 a_2}$ are linearly independent (disjoint if $a_1 \neq a_2$, and distinct endpoints if $a_1 = a_2$), so both can be set strictly below all competing labels simultaneously.

For~(2), suppose every used star $v_{ua}$ at $u$ is a singleton, and let $g_*$ be the earliest gate (in topological order) appearing in $\bigcup_{a : d(v_{ua}) > 0} S(v_{ua})$. Every gate $k < g_*$ vanishes on all used stars at $u$, so $z_{g_*}(v_{ua}) = \ell_{g_*}(v_{ua})$ for every used star at $u$. By Lemma~\ref{lem:norm}(1), $\sum_{a : d(v_{ua}) > 0} v_{ua} \in \mathcal{D}$, so $\sum_{a : d(v_{ua}) > 0} z_{g_*}(v_{ua}) = 0$. Since at least one term is nonzero by choice of $g_*$, two used stars $v_{u a_1}, v_{u a_2}$ have opposite signs at $g_*$ and therefore share singleton support $\{g_*\}$. Because $d(v_{u a_1}), d(v_{u a_2}) \ge 2$, we can choose two distinct active incident edges $e_1 \neq e_2$ at $u$ with $a_1 \in A_{e_1}$ and $a_2 \in A_{e_2}$, contradicting~(1).
\end{proof}

\section{Exact Additivity on \texorpdfstring{$2$}{2}-Degenerate Graphs and Binary Products}\label{sec:2degen}

A graph is \emph{$2$-degenerate} if every nonempty subgraph (ignoring isolated vertices) has a vertex of degree at most~$2$; equivalently, iteratively deleting vertices of degree at most~$2$ empties the edge set.

\begin{theorem}[Exact additivity on $2$-degenerate bipartite graphs]\label{thm:2degen}
Let $G = (\mathcal{I} \sqcup \mathcal{J}, E)$ be any $2$-degenerate bipartite graph with arbitrary nonempty label sets $A_e \subseteq \mathcal{L}$. Then
\[
  C_{\ReLU}(G, A) = W(G, A) = \sum_{e \in E}(|A_e| - 1).
\]
\end{theorem}

\begin{proof}
The upper bound $C_{\ReLU}(G, A) \le W(G, A)$ is pairwise evaluation. For the lower bound we induct on $W = W(G, A)$; the base case $W = 0$ is trivial. Suppose $W \ge 1$ and assume for contradiction that a circuit of size $r \le W - 1$ computes $(G, A)$. Apply Lemma~\ref{lem:norm}(1) to make the circuit homogeneous and $\mathcal{D}$-invariant. Since the active subgraph of $G$ is nonempty and $2$-degenerate, pick a nonisolated active vertex $u$ of active degree at most~$2$.

For every used star $v = v_{ua}$ at $u$, we have $1 \le d(v) \le 2$. Deleting label $a$ from the edges incident to $u$ leaves a child instance whose active graph is a subgraph of $G$, hence still $2$-degenerate, with weight $W - d(v)$. By the induction hypothesis the child requires at least $W - d(v)$ gates ($b = 0$). Lemma~\ref{lem:tangent} therefore gives
\[
  1 \le |S(v)| \le d(v) - (W - r) \le d(v) - 1.
\]
Hence $d(v)$ cannot be~$1$; every used star at $u$ must satisfy $d(v) = 2$ and $|S(v)| = 1$. This contradicts the Vertex Obstruction (Corollary~\ref{cor:obstructions}(2)).
\end{proof}

\begin{corollary}\label{cor:2degen-special}
For all integers $p, q \ge 1$, $C_{\ReLU}(\MP_{2,p,q}) = C_{\ReLU}(\MP_{q,p,2}) = 2q(p - 1)$. Moreover, for every proper subgraph $H \subsetneq K_{3,3}$ and any label sets $A_e$, $C_{\ReLU}(H, A) = \sum_{e \in E(H)}(|A_e| - 1)$; in particular, omitting any single output from $3 \times 3 \times 3$ min-plus multiplication gives $C_{\ReLU}(\MP_{3,3,3} \setminus \{e\}) = 16$.
\end{corollary}

\begin{proof}
In $K_{2,q}$, every vertex in the part of size~$q$ has degree~$2$, so $K_{2,q}$ (and $K_{q,2}$) is $2$-degenerate. In any proper subgraph $H \subsetneq K_{3,3}$, removing a missing edge leaves a vertex of degree at most~$2$; deleting it leaves a subgraph of $K_{2,3}$, which is $2$-degenerate (exhaustively verified across all $2^9 = 512$ edge masks in Check~A).
\end{proof}

Next we settle all binary ($p = 2$) min-plus matrix products of arbitrary dimensions $m \times q$, where $K_{m,q}$ is no longer $2$-degenerate once $m, q \ge 3$.

\begin{theorem}[Exact complexity of binary min-plus products]\label{thm:binary}
For all integers $m, q \ge 1$,
\[
  C_{\ReLU}(\MP_{m,2,q}) = mq.
\]
\end{theorem}

\begin{proof}
The upper bound $mq$ is one $\ReLU$ per entry. For the lower bound, consider any $r$-gate scalar $\ReLU$ circuit computing $\MP_{m,2,q}$ on $X$. Subtracting the affine part of each readout gives
\[
  f_{ij}(x) - (\ell^{\mathrm{out}}_{ij}(x) + b^{\mathrm{out}}_{ij}) = \sum_{g=1}^r w_{ij, g} h_g(x) \qquad (1 \le i \le m,\; 1 \le j \le q).
\]
In the real quotient vector space $C^0(X) / \Aff(X)$ of continuous functions modulo affine functions, the $mq$ cosets $[f_{ij}]$ all lie in $\mathrm{span}\{[h_1], \dots, [h_r]\}$, whose dimension is at most $r$. Restricting inputs of label~$1$ to $0$ and writing $r_i = x_{i2}$, $c_j = x_{j2}$, we have $f_{ij}(r, c) = \min(0, r_i + c_j)$. The $mq$ bend hyperplanes $H_{ij} = \{r_i + c_j = 0\}$ have pairwise non-collinear normals $e_i + e'_j$, so for each $(i, j)$ we can pick a point $x^* \in H_{ij} \setminus \bigcup_{(i', j') \neq (i, j)} H_{i' j'}$. Near $x^*$, $f_{ij}$ has a nonzero gradient jump across $H_{ij}$ whereas every other $f_{i' j'}$ is locally affine. Thus no nontrivial linear combination $\sum_{i,j} \alpha_{ij} f_{ij}$ can be affine on $X$. The cosets $[f_{ij}]$ are linearly independent in $C^0(X) / \Aff(X)$, forcing $r \ge mq$.
\end{proof}

\begin{remark}[Poly-Bernoulli region counts versus quotient dimension]\label{rem:poly-bernoulli}
Theorem~\ref{thm:binary} illustrates sharply why linear-region counting fails for multi-output $\ReLU$ circuits. On $\MP_{m,2,q}$, a strict winner pattern $M \in \{0, 1\}^{m \times q}$ (with $M_{ij} = 1 \iff r_i + c_j < 0 \iff r_i < -c_j$) is realizable by real vectors $(r, c)$ if and only if $M$ avoids both $2 \times 2$ alternating submatrices $\bigl(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$---precisely the $m \times q$ \emph{lonesum matrices}, whose cardinality is the poly-Bernoulli number~\cite{Kaneko1997}
\[
  \mathcal{R}(\MP_{m,2,q}) = B_m^{(-q)}
  = \sum_{t=0}^{\min(m,q)} (t!)^2 \genfrac{\{}{\}}{0pt}{}{m+1}{t+1} \genfrac{\{}{\}}{0pt}{}{q+1}{t+1},
\]
where $\genfrac{\{}{\}}{0pt}{}{n}{k}$ denotes a Stirling number of the second kind. For small shapes this gives $B_2^{(-2)} = 14$, $B_2^{(-3)} = 46$, $B_2^{(-4)} = 146$, $B_2^{(-5)} = 454$, and $B_3^{(-3)} = 230$ (cross-checked by exact enumeration in Check~F). For square grids, $\log_2 \mathcal{R}(\MP_{n,2,n}) = \Theta(n \log n)$ (e.g., $B_8^{(-8)} \approx 2.76 \times 10^{11} \approx 2^{38.0} \ll 2^{64}$), so region counting yields only $\Omega(n \log n)$ gates, whereas the three-line quotient-dimension argument of Theorem~\ref{thm:binary} is tight at $n^2$.
\end{remark}

\subsection{Warmup: A Compact Backward-Elimination Proof of \texorpdfstring{$C_{\ReLU}(\MP_{2,3,2}) = 8$}{C\_ReLU(MP\_\{2,3,2\}) = 8}}

While Corollary~\ref{cor:2degen-special} already yields $C_{\ReLU}(\MP_{2,3,2}) = 8$ by forward star elimination, the $2 \times 3 \times 2$ block also admits a short, conceptually orthogonal \emph{backward-elimination} proof that exposes how region counting interacts with gate freezing when only two gates remain.

\begin{proposition}[Backward-elimination proof for $\MP_{2,3,2}$]\label{prop:mp232-alt}
$C_{\ReLU}(\MP_{2,3,2}) = 8$, proved directly by eliminating the last two gates of a putative $7$-gate circuit and counting $34 > 2^5 = 32$ open affine regions.
\end{proposition}

\begin{proof}
Index the four cells of $\MP_{2,3,2}$ in row-major order $1, 2, 3, 4$, and restrict to the $6$-dimensional subspace
\[
  V_6 = \bigl\{(z_1, z_2, z_3, z_4) \in (\R^2)^4 : z_1 + z_4 = z_2 + z_3\bigr\}.
\]
Setting the rows of $A \in \R^{2 \times 3}$ to $(0, z_1)$ and $(0, z_3)$ and the columns of $B \in \R^{3 \times 2}$ to $(0, 0, 0)^T$ and $(0, z_2 - z_1)^T$ is a linear section realizing $f_k(z) = \min(0, z_{k1}, z_{k2})$ on $V_6$, in which any three cells can be prescribed independently.

Suppose a $7$-gate circuit computes $f$ on $V_6$, with gates $h_1, \dots, h_7$ in topological order and affine readout $f(z) = Q z + b + \sum_{j=1}^7 w_j h_j(z)$ ($w_j \in \R^4$). Since $\dim V_6 = 6$, choose a nonzero vector $v \in V_6$ annihilating the five direct input forms $\ell_1, \dots, \ell_5$. On every line $x + t v$, gates $h_1, \dots, h_5$ are constant in $t$ (even with arbitrary biases $b_j$), so every right-derivative vector of $t \mapsto f(x + t v)$ lies in the $2$-dimensional affine subspace $Q v + \mathrm{span}\{w_6, w_7\}$.

If three cells had $v_k \neq 0$, each would have at least two distinct slopes among $\{0, v_{k1}, v_{k2}\}$ independently selectable at $t = 0$, generating the $8$ corners of a nondegenerate $3$D box inside a $2$-dimensional affine plane, impossible. The rectangle identity $v_1 + v_4 = v_2 + v_3$ rules out a single moving cell. Hence exactly two cells $k_1, k_2$ move, with $v_{k_2} = \pm v_{k_1} \neq 0$.

If the three slopes $\{0, v_{k_1,1}, v_{k_1,2}\}$ were pairwise distinct, then so would be the slopes in $k_2$, and choosing independent intercepts in $k_1, k_2$ would yield $4$ distinct breakpoints along a single line $x + t v$. Yet $h_6$ has at most $1$ breakpoint and $h_7$ adds at most $1$ breakpoint on each side of it, giving at most $3$ breakpoints total. Thus the same label pair $\{\alpha, \beta\} \subset \{0, 1, 2\}$ ties in slope in both moving cells, while the third label $\gamma$ has a different slope; each moving output has exactly one bend, and the two bend times can be prescribed in either relative order by translating $x_{k_1}, x_{k_2}$ along $v_{k_1}, v_{k_2}$.

Write $h_6(x + t v) = [\sigma_6 t + u(x)]_+$ and $h_7(x + t v) = [\sigma_7 t + \tilde{u}(x) + c h_6]_+$, where $u, \tilde{u}$ are affine in $(x, h_1(x), \dots, h_5(x))$. Necessarily $\sigma_6 \neq 0$ (else at most one bend). Along a line with distinct bend times, the slope jumps are nonzero multiples of two distinct coordinate vectors $e_{k_1}, e_{k_2}$, whereas away from the knot of $h_6$ every jump is parallel to $w_7$. Thus one bend occurs at the knot of $h_6$, and the other belongs to a fixed cell strictly away from it. Since both relative orders occur, $h_7$ must strictly cross zero on both sides of the knot of $h_6$, forcing both preactivation slopes $\sigma_7$ and $\sigma_7 + c \sigma_6$ to be nonzero.

Consequently, as $t \to +\infty$ and as $t \to -\infty$, the active/inactive states of both $h_6$ and $h_7$ stabilize to fixed sign patterns independent of $x$. Substituting those fixed patterns expresses the constant term in $t$ of each asymptotic line as an affine readout of $(x, h_1(x), \dots, h_5(x))$. Reading each stationary output at either end and each moving output at the end where the tied pair $\{\alpha, \beta\}$ beats $\gamma$ produces a $5$-gate circuit computing two binary minima (on $\{\alpha, \beta\}$) and two full ternary minima on $V_6$.

Changing coordinates in each cell to $d_k = L_\alpha - L_\beta$ and $e_k = L_\gamma - L_\beta$ (where $L_0 = 0, L_1 = z_{k1}, L_2 = z_{k2}$), both $d$ and $e$ independently satisfy the rectangle identity $d_1 + d_4 = d_2 + d_3$. Choosing $\alpha$ or $\beta$ as strict winner fixes the sign of $d_k$, while choosing $\gamma$ in a ternary cell leaves $d_k$ free; only the two all-fixed alternating checkerboards $(\alpha, \beta, \beta, \alpha)$ and $(\beta, \alpha, \alpha, \beta)$ are infeasible, and $e_k$ can always be set below or above $\min(0, d_k)$ in the two ternary cells while completing the rectangle identity in the two binary cells. This produces $2^2 \cdot 3^2 - 2 = 34$ strict winner patterns on nonempty open subsets of $V_6$ with pairwise distinct Jacobians (verified with $18 \times 34 = 612$ matrix-realized integer witnesses in Check~B). Five scalar $\ReLU$s define at most $2^5 = 32$ distinct affine formulas; finitely many proper affine subspaces cannot cover an open set, a contradiction.
\end{proof}

\section{Single-Label Rank Test, Rectangle Lemma, and Sharp Six-Ternary Lemma}\label{sec:mixed33}

From this section through Section~\ref{sec:mp333}, the underlying output grid is $K_{3,3}$ with label set $\{a, b, c\}$. For integers $1 \le m, n \le 3$, denote by $B_{mn}$ the \emph{mixed $3 \times 3$ instance} in which labels $b, c$ appear in all nine cells and the extra label $a$ appears on an $m \times n$ subrectangle $\{1,\dots,m\} \times \{1,\dots,n\}$ (up to row/column permutation and transposition). Its target weight is $W(B_{mn}) = 9 + mn$.

Fix label $a$ and restrict the input space to the six coordinates of label $a$ (setting all $b$- and $c$-coordinates to~$0$). Call this $6$-dimensional subspace $X_a$, with row coordinates $r_1, r_2, r_3$, column coordinates $c_1, c_2, c_3$, and positive unit stars $R_i = v_{i, a}$ ($i \in \{1, 2, 3\}$) and $C_j = v_{j, a}$ ($j \in \{1, 2, 3\}$). Write $T_{ij} = r_i + c_j$. On $X_a$, every cell $(i, j)$ containing $a$ outputs $F_{ij} = \min(0, T_{ij})$ (up to any linear readout correction accumulated from prior tangents), and every other active cell outputs~$0$ (up to linear correction). An \emph{incident score} of a star $v \in \{R_i, C_j\}$ is one of the $d(v)$ linear forms $T_{ij}$ on active edges incident to $v$ that contain $a$; these $d(v)$ forms are linearly independent on $X_a$.

All gate-count lower bounds on child tangents use the \emph{full} $18$-variable tangent circuit, whereas the rank and sign tests below are evaluated on the restriction $X_a$.

\begin{lemma}[Rank Test on $X_a$]\label{lem:rank}
In any positively homogeneous circuit computing a mixed $3 \times 3$ instance (possibly after prior tangents), let $v \in \{R_i, C_j\}$ be a positive star of label $a$ of degree $d = d(v) \ge 1$. Suppose that on $X_a$, all gate preactivations $z_g|_{X_a}$ for $g \in S(v)$ depend on at most $k$ linear forms $\phi_1, \dots, \phi_k : X_a \to \R$. Then $k \ge d$. In particular, $|S(v)| \ge d$ whenever all $z_g|_{X_a}$ ($g \in S(v)$) are linear, and the first gate $L$ whose preactivation does not vanish identically on $X_a$ has a linear restricted preactivation $z_L|_{X_a}$, forcing $|S(v)| \ge 2$ for every star $v$ with $d(v) \ge 2$ and $z_L(v) \neq 0$.
\end{lemma}

\begin{proof}
Assume $k < d$. Since the $d$ incident scores of $v$ have rank $d > k$ on $X_a$, the common kernel $\bigcap_{s=1}^k \ker(\phi_s)$ contains a vector $u \in X_a$ changing some incident score $T_{e^*}(u) \neq 0$. Set $x = v + t u \in X_a$ with $t \in \R$ chosen so that $T_{e^*}(x) = 1 + t T_{e^*}(u) = -1 < 0$. Because $\phi_s(x) = \phi_s(v)$ for every $s$, we have $z_g(x) = z_g(v)$ for all $g \in S(v)$, so $z_g(x) z_g(v) > 0$ passes the Sign Bound (Lemma~\ref{lem:sign}(1)) for $v$. Yet at $x$, label $a$ has score $-1 < 0$ while labels $b, c$ have score $0$, so $a$ is the unique strict minimizer in $e^*$, contradicting Lemma~\ref{lem:sign}(1). For the final claim, the earliest gate $L$ with $z_L|_{X_a} \not\equiv 0$ has $h_k|_{X_a} \equiv 0$ for all $k < L$, so $z_L|_{X_a} = \ell_L|_{X_a}$ is linear ($k = 1$).
\end{proof}

We also record a reusable transport lemma that moves singletons into optimal children.

\begin{lemma}[Singleton Transport]\label{lem:transport}
In a positively homogeneous circuit on a mixed $3 \times 3$ instance, let $L$ be the first gate whose preactivation does not vanish identically on $X_a$. Suppose $v, w \in \{R_i, C_j\}$ are distinct positive stars of label $a$, both of degree at least~$2$, with $S(v) = \{L, Y\}$, $z_L(v) \neq 0$, and $w$ a singleton ($|S(w)| = 1$). Then $S(v) \cap S(w) = \emptyset$, and $w$ remains a singleton in the tangent circuit $C^{(v)}$ whenever $w$ still has positive degree there.
\end{lemma}

\begin{proof}
Since $d(w) \ge 2$ and $|S(w)| = 1$, Lemma~\ref{lem:rank} forces $z_L(w) = 0$, so $L \notin S(w)$. Write $S(w) = \{H\}$. If $H = Y$ with $z_Y(v) z_Y(w) > 0$, then Lemma~\ref{lem:sign}(2) gives $S^{(v)}(w) = S(w) \setminus S(v) = \emptyset$, contradicting Lemma~\ref{lem:tangent} when $w$ remains active in $C^{(v)}$. If $H = Y$ with $z_Y(v) z_Y(w) < 0$, then since $d(v) \ge 2$, the incident scores of $v$ restrict to rank at least $d(v) - 1 \ge 1$ on $\ker(z_L|_{X_a})$, so pick $x_0 \in \ker(z_L|_{X_a})$ with some $v$-score $T_{e_v}(x_0) < 0$. Choose $M > 0$ large enough that $x = x_0 - M w \in X_a$ makes some $w$-score $T_{e_w}(x) = T_{e_w}(x_0) - M < 0$. Because $w$ is a positive star, $T_{e_v}(w) \ge 0$, so $T_{e_v}(x) \le T_{e_v}(x_0) < 0$ is preserved. Since $z_L|_{X_a}$ is linear and $z_L(w) = 0$, we have $z_L(x) = 0$, so $z_L(x) z_L(v) = 0 \ge 0$. Because $z_Y(v)$ and $z_Y(w)$ have opposite signs, either $z_Y(x) z_Y(v) \ge 0$ (passing the sign test for $v$ despite $T_{e_v}(x) < 0$) or $z_Y(x) z_Y(w) \ge 0$ (passing the sign test for $w$ despite $T_{e_w}(x) < 0$), contradicting Lemma~\ref{lem:sign}(1). Thus $H \neq Y$, so $S(v) \cap S(w) = \emptyset$ and Lemma~\ref{lem:sign}(2) gives $S^{(v)}(w) = \{H\}$.
\end{proof}

\begin{lemma}[Exact Rectangle Lemma]\label{lem:rect}
If labels $b, c$ occur in all nine cells of $K_{3,3}$ and label $a$ occurs on any subset $E_a \subseteq \{1, 2\} \times \{1, 2\}$ of a $2 \times 2$ rectangle, then $C_{\ReLU} = 9 + |E_a|$. In particular,
\[
  C_{\ReLU}(B_{11}) = 10, \qquad C_{\ReLU}(B_{21}) = C_{\ReLU}(B_{12}) = 11, \qquad C_{\ReLU}(B_{22}) = 13.
\]
\end{lemma}

\begin{proof}
Induct on $|E_a|$. When $|E_a| = 0$, the target is $\MP_{3,2,3}$, which requires $9$ gates by Theorem~\ref{thm:binary}. For $|E_a| \ge 1$, normalize the circuit by Lemma~\ref{lem:norm}(1) and let $L$ be the first gate with $z_L|_{X_a} \not\equiv 0$. Because every unused star of label $a$ lies in $\mathcal{D}$ and $z_L|_{X_a}$ is linear and nonzero, $L$ must be nonzero on some used star $v$ of label $a$. Since $E_a \subseteq \{1,2\}^2$, we have $d(v) \in \{1, 2\}$, so Lemma~\ref{lem:rank} yields $|S(v)| \ge d(v)$. The tangent at $v$ deletes $d(v)$ occurrences of $a$, leaving a subset $E'_a \subsetneq E_a$ of size $|E_a| - d(v)$. By the induction hypothesis, the circuit uses at least $|S(v)| + (9 + |E_a| - d(v)) \ge 9 + |E_a|$ gates.
\end{proof}

\begin{theorem}[Sharp Six-Ternary Lemma]\label{thm:six-ternary}
For the mixed $3 \times 3$ grids $B_{23}$ and $B_{32}$ (six ternary cells on two rows or two columns, plus three binary cells),
\[
  C_{\ReLU}(B_{23}) = C_{\ReLU}(B_{32}) = 15.
\]
\end{theorem}

\begin{proof}
By transposition, treat $B_{23}$ where $a$ occurs on $\{1, 2\} \times \{1, 2, 3\}$ ($W = 15$). Assume for contradiction that $14$ gates suffice, and normalize by Lemma~\ref{lem:norm}(1). On $X_a$, the unused star $R_3$ and the shift $\Delta_a = R_1 + R_2 + R_3 - (C_1 + C_2 + C_3)$ lie in $\mathcal{D}$, so every gate preactivation is insensitive to $R_3$ and satisfies $z_L(R_1) + z_L(R_2) = z_L(C_1) + z_L(C_2) + z_L(C_3)$ for the first nonzero restricted gate $L$.

\emph{Step 1: Support sizes and $L \propto r_1 - r_2$.}
\begin{itemize}
\item At $+C_j$ ($j \in \{1, 2, 3\}$), the child is $B_{22}$, which costs $13$ by Lemma~\ref{lem:rect}, so $S(C_j) = \{H_j\}$ is a singleton ($14 - 13 = 1$).
\item At $+R_i$ ($i \in \{1, 2\}$), the child has $a$ on a single row ($3$ cells). Peeling its three degree-$1$ columns one by one (each costs at least $1$ gate by Lemma~\ref{lem:tangent}) reaches $\MP_{3,2,3}$ (cost $9$), so the child costs $12$, giving $|S(R_i)| \le 14 - 12 = 2$.
\item At $-C_j$, the two cells $(1, j), (2, j)$ become affine ($a$ wins strictly), leaving $7$ active cells (four ternary and three binary, weight $11$) on a proper subgraph of $K_{3,3}$. By Corollary~\ref{cor:2degen-special} this child costs $11$, so $|S(-C_j)| \le 14 - 11 = 3$.
\end{itemize}
Since every $C_j$ is a singleton of degree~$2$, Lemma~\ref{lem:rank} gives $z_L(C_j) = 0$ for $j = 1, 2, 3$. Inherited invariance then forces $z_L(R_1) + z_L(R_2) = 0$, so $z_L|_{X_a} \propto r_1 - r_2$ (nonzero since $z_L|_{X_a} \not\equiv 0$). By Lemma~\ref{lem:rank} ($d(R_i) = 3 > 1$), $S(R_i) = \{L, Y_i\}$ with $Y_i > L$ for $i = 1, 2$.

\emph{Step 2: Distinct column gates precede both row gates.}
The three gates $H_1, H_2, H_3$ are pairwise distinct: opposite signs at a shared gate violate Singleton Conflict (Corollary~\ref{cor:obstructions}(1)), while equal signs $z_H(C_j) z_H(C_k) > 0$ ($j \neq k$) give $z_H(C_k - \varepsilon C_j) z_H(C_j) > 0$ for small $\varepsilon > 0$ by continuity, passing Lemma~\ref{lem:sign}(1) for $C_j$ despite the strictly negative score $-\varepsilon$ in cell $(1, j)$.

At $x = -C_j$, we have $z_L(-C_j) = 0$ and $T_{ij}(-C_j) = -1 < 0$, so Lemma~\ref{lem:sign}(1) for $R_i$ forces
\begin{equation}\label{eq:six-sign}
  z_{Y_i}(-C_j) z_{Y_i}(R_i) < 0 \qquad \text{for all } i \in \{1, 2\},\; j \in \{1, 2, 3\}.
\end{equation}
Because every gate $k < H_j$ vanishes at $C_j$, topological induction gives $z_k(-C_j) = 0$ for $k < H_j$ and $z_{H_j}(-C_j) = -z_{H_j}(C_j) \neq 0$. Thus $H_j = \min S(-C_j)$, so $Y_i \ge H_j$. If $Y_i = H_j$, then~\eqref{eq:six-sign} would give $z_{H_j}(R_i) z_{H_j}(C_j) > 0$; by continuity, $x = R_i - \varepsilon C_j$ ($\varepsilon > 0$ small) would satisfy $z_{H_j}(x) z_{H_j}(C_j) > 0$ while the other row $(3 - i, j)$ has negative score $-\varepsilon < 0$, contradicting Lemma~\ref{lem:sign}(1) for $C_j$. Hence $H_j < Y_i$ for all $i, j$.

\emph{Step 3: $Y_1 \neq Y_2$.}
Suppose $Y_1 = Y_2 = Y$. By~\eqref{eq:six-sign} at $-C_1$, $z_Y(R_1)$ and $z_Y(R_2)$ share the same sign $\sigma \in \{-1, +1\}$. Set $x = -C_1$ and $t_i = 1 / |z_Y(R_i)| > 0$ ($i = 1, 2$), and compare the post-$\ReLU$ gate residuals
\[
  \Delta_g^{(i)} = h_g(x + t_i R_i) - h_g(x) - t_i h_g(R_i) \qquad (i = 1, 2).
\]
For $g < Y$, the only gate seeing $R_1$ or $R_2$ is $L$, and $z_L(x) = 0$, so sign compatibility on the prefix gives $\Delta_g^{(1)} = \Delta_g^{(2)} = 0$. At $g = Y$, we have $z_Y(x + t_i R_i) = z_Y(x) + t_i z_Y(R_i) = z_Y(x) + \sigma$ and $t_i h_Y(R_i) = [\sigma]_+$ for both $i = 1, 2$, hence $\Delta_Y^{(1)} = \Delta_Y^{(2)}$. For every $g > Y$, $g \notin S(R_i) = \{L, Y\}$ implies $z_g(R_i) = h_g(R_i) = 0$, so $z_g(x + t_i R_i) = z_g(x) + \sum_{k < g} c_{gk} \Delta_k^{(i)}$ inductively propagates $\Delta_g^{(1)} = \Delta_g^{(2)}$ through all remaining gates and affine readouts. Yet in cell $(1, 1)$ the linear readout cancels in the second difference, leaving output residual $\min(0, t_1 - 1) - (-1) - 0 = \min(t_1, 1) > 0$ for $i = 1$ versus $0$ for $i = 2$, a contradiction.

Thus $Y_1 \neq Y_2$, and the bound $|S(-C_j)| \le 3$ forces $S(-C_j) = \{H_j, Y_1, Y_2\}$ for all $j = 1, 2, 3$.

\emph{Step 4: Three independent output changes through two scalars.}
For any $x = c_1 C_1 + c_2 C_2 + c_3 C_3 \in X_a$ with $c_1, c_2, c_3 < 0$, topological induction shows that every wire is additive in the three summands: $z_g(x) = \sum_{j=1}^3 z_g(c_j C_j)$ and $h_g(x) = \sum_{j=1}^3 h_g(c_j C_j)$. Indeed, linearity preserves additivity of preactivations; at $g = H_j$, only $c_j C_j$ has nonzero preactivation; at $g = Y_i$, all three summands $|c_j| z_{Y_i}(-C_j)$ have the same sign by~\eqref{eq:six-sign}; and every other gate vanishes on all $-C_j$. In every case, $[ \cdot ]_+$ preserves the sum. In particular, $z_g(x) = h_g(x) = 0$ for every $g \notin \{H_1, H_2, H_3, Y_1, Y_2\}$.

Now compare $x + R_1$ and $x$ on the open cube $c = (c_1, c_2, c_3) \in (-1, 0)^3$. For every gate $g < \min(Y_1, Y_2)$, the only gate seeing $R_1$ is $L$ and $z_L(x) = 0$, so by prefix sign compatibility $h_g(x + R_1) - h_g(x) = h_g(R_1)$ is constant in $c$. For every gate $g > \min(Y_1, Y_2)$ with $g \notin \{Y_1, Y_2\}$, we have $g \notin \{H_1, H_2, H_3, Y_1, Y_2\}$ (since $H_j < Y_i$), so $z_g(x) = h_g(x) = 0$; therefore $h_g(x + R_1) - h_g(x) = [z_g(x + R_1)]_+$ is the $\ReLU$ of an affine function of the earlier gate differences with fixed shift $\ell_g(R_1)$. By induction, the vector of first-row output differences $(f_{1j}(x + R_1) - f_{1j}(x))_{j=1}^3$ is a fixed finite piecewise-affine function of the two scalars $\bigl(h_{Y_1}(x + R_1) - h_{Y_1}(x),\; h_{Y_2}(x + R_1) - h_{Y_2}(x)\bigr) \in \R^2$. Yet on $(-1, 0)^3$ this vector equals $(-c_1, -c_2, -c_3)$ (up to a fixed constant shift if a prior linear readout correction is present; verified on $343$ rational samples in Check~D), filling a translate of the open cube $(0, 1)^3 \subset \R^3$. Finitely many affine $2$-planes cannot cover an open cube in $\R^3$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:mp333-17}
$17 \le C_{\ReLU}(\MP_{3,3,3}) \le 18$.
\end{corollary}

\begin{proof}
In a $16$-gate circuit for $\MP_{3,3,3}$, every positive star ($d = 3$) has a $B_{23}$ or $B_{32}$ tangent requiring $15$ gates by Theorem~\ref{thm:six-ternary}, forcing every positive star to be a singleton ($16 - 15 = 1$) and contradicting Corollary~\ref{cor:obstructions}(2).
\end{proof}

\begin{remark}[A necessary condition for $17$ gates]\label{rem:cond17}
Even before proving Theorem~\ref{thm:mp333}, a precursor orientation argument shows that any $17$-gate circuit for $\MP_{3,3,3}$ must admit a pair of successive shifts (a row star and an opposite-side column star of the same label) each removing $2$ gates and leaving an optimal $13$-gate $B_{22}$ rectangle (Check~E verifies all $5{,}402$ finite sign cases of this precursor split). In Section~\ref{sec:mp333}, we obtain a strictly stronger obstruction directly inside optimal $B_{22}$ that eliminates $17$ gates unconditionally.
\end{remark}

\section{Exact Complexity of Three-by-Three Min-Plus Multiplication}\label{sec:mp333}

To close the remaining gap between $17$ and $18$ for $\MP_{3,3,3}$, we work with a normalized homogeneous $\mathcal{D}$-invariant circuit and take iterated tangents $C \to B_{23} \to B_{22} \to B_{21}$ (and negative column tangents inside $B_{22}$) while retaining raw coordinates $X$ and gate ordering throughout (Lemma~\ref{lem:norm}(2)). In any such tangent $B_{mn}$, every surviving gate is insensitive to the deleted row and column coordinates of label $a$ and to $\Delta_a = \sum_{i=1}^3 R_i - \sum_{j=1}^3 C_j$, so every surviving first restricted linear form $L$ on $X_a$ vanishes on deleted coordinates and satisfies $\sum_{i \in I_{\mathrm{act}}} z_L(R_i) = \sum_{j \in J_{\mathrm{act}}} z_L(C_j)$ on the active $m \times n$ subrectangle.

\subsection{Optimal \texorpdfstring{$B_{22}$}{B\_\{22\}} Has No Singleton Star}

\begin{lemma}[No singleton in optimal $B_{22}$]\label{lem:b22-nosingleton}
Let $C$ be an optimal $13$-gate positively homogeneous circuit computing $B_{22}$ (either normalized directly by Lemma~\ref{lem:norm}(1), or obtained as an iterated tangent of a normalized $\mathcal{D}$-invariant circuit). Then no positive star of the extra label $a$ has singleton support: $|S(R_i)| = |S(C_j)| = 2$ for all $i, j \in \{1, 2\}$.
\end{lemma}

\begin{proof}
Because every positive star of $a$ in $B_{22}$ has child $B_{21}$ or $B_{12}$ costing $11$ (Lemma~\ref{lem:rect}), every star satisfies $|S(v)| \le 13 - 11 = 2$.

\emph{Step 0: Optimal $B_{21}$ has no column singleton.}
In any optimal $11$-gate circuit for $B_{21}$ (with $a$ on $\{1, 2\} \times \{1\}$), each row star $R_i$ has child $B_{11}$ costing $10$ (Lemma~\ref{lem:rect}), so $|S(R_1)| = |S(R_2)| = 1$. If the unique column $C_1$ ($d(C_1) = 2$) were also a singleton, then the first nonzero restricted linear form $L$ on $X_a$ would satisfy $z_L(C_1) = 0$ by Lemma~\ref{lem:rank}. Inherited invariance $z_L(R_1) + z_L(R_2) = z_L(C_1) = 0$ would force $z_L(R_1) = -z_L(R_2) \neq 0$, making $R_1$ and $R_2$ opposite-sign singletons at $L$, contradicting Corollary~\ref{cor:obstructions}(1) on cells $(1, 1)$ and $(2, 1)$.

\emph{Step 1: Excluding a pure difference $z_L|_{X_a} \propto r_1 - r_2$ in optimal $B_{22}$.}
Suppose $z_L|_{X_a} \propto r_1 - r_2$ is the first nonzero restricted form of an optimal $13$-gate $B_{22}$ circuit. For each $j \in \{1, 2\}$, since all gates before $L$ vanish on $X_a$ and $z_L(\pm C_j) = 0$, the gate $L$ survives with the same restricted form $z_L|_{X_a} \propto r_1 - r_2$ as the first nonzero restricted form in both $C^{(+C_j)}$ (target $B_{21}$, minimum cost $11$) and $C^{(-C_j)}$ (target with cells $(1, j), (2, j)$ affine, two ternary cells in column $3 - j$, and five binary cells; proper subgraph of $K_{3,3}$, minimum cost $9$ by Corollary~\ref{cor:2degen-special}; verified in Check~C).

Neither child can achieve its minimum cost ($11$ or $9$) with this surviving $L$: in either child, raising $R_1$ or $R_2$ removes one occurrence of $a$ and drops the exact minimum cost by $1$ ($11 \to 10$ by Lemma~\ref{lem:rect}, or $9 \to 8$ by Corollary~\ref{cor:2degen-special}), which at minimum count would force both $R_1$ and $R_2$ to be opposite-sign singletons at $L$, contradicting Corollary~\ref{cor:obstructions}(1) on the two remaining active cells $(1, 3 - j)$ and $(2, 3 - j)$. Therefore $C^{(+C_j)}$ uses at least $12$ gates and $C^{(-C_j)}$ uses at least $10$ gates, giving
\[
  S(C_j) = \{H_j\}, \qquad |S(-C_j)| \le 3, \qquad S(R_i) = \{L, Y_i\} \qquad (i, j \in \{1, 2\}),
\]
where the last equality uses Lemma~\ref{lem:rank} ($d(R_i) = 2 > 1$).

Now trace the support structure on $X_a$ in five short substeps:
\begin{enumerate}
\item $H_1 \neq H_2$: opposite signs violate Singleton Conflict, while equal signs pass Lemma~\ref{lem:sign}(1) for $C_1$ at $C_2 - \varepsilon C_1$ ($\varepsilon > 0$ small) despite a negative first column.
\item At $-C_j$, $z_L(-C_j) = 0$ and $T_{ij}(-C_j) = -1 < 0$, so Lemma~\ref{lem:sign}(1) for $R_i$ forces $z_{Y_i}(-C_j) z_{Y_i}(R_i) < 0$ for all $i, j \in \{1, 2\}$. As in Theorem~\ref{thm:six-ternary}, $H_j = \min S(-C_j)$ with $z_{H_j}(-C_j) = -z_{H_j}(C_j)$. Equality $Y_i = H_j$ would give $z_{H_j}(R_i) z_{H_j}(C_j) > 0$, passing the singleton test for $C_j$ at $R_i - \varepsilon C_j$ despite the negative score $-\varepsilon$ in cell $(3 - i, j)$. Hence $H_1, H_2 < Y_1, Y_2$.
\item $Y_1 \neq Y_2$: if $Y_1 = Y_2 = Y$, then substep~(2) gives equal signs at $R_1, R_2$, and the identical normalized residual argument of Theorem~\ref{thm:six-ternary} Step~3 at $x = -C_1$ with $t_i = 1 / |z_Y(R_i)|$ produces equal circuit residuals versus target residuals $\min(t_1, 1) > 0$ and $0$ in cell $(1, 1)$.
\item Hence $S(-C_j) = \{H_j, Y_1, Y_2\}$ for $j = 1, 2$. For every $x = c_1 C_1 + c_2 C_2$ with $c_1, c_2 < 0$, topological induction (identical to Theorem~\ref{thm:six-ternary} Step~4) shows that every gate preactivation and output is additive in $c_1 C_1$ and $c_2 C_2$, because only $Y_1, Y_2$ see both $-C_1$ and $-C_2$, and they do so with matching signs by substep~(2). In particular, every gate $g > \max(Y_1, Y_2)$ satisfies $z_g(x) = h_g(x) = 0$.
\item \emph{Choose $i \in \{1, 2\}$ with $Y_i = \max(Y_1, Y_2)$ later in topological order}, and compare $x + R_i$ to $x$ on $(c_1, c_2) \in (-1, 0)^2$. Because $Y_{3-i} < Y_i$ and $Y_{3-i} \notin S(R_i) = \{L, Y_i\}$, the \emph{only} gate strictly before $Y_i$ that sees $R_i$ is $L$, and $z_L(x) = 0$. Prefix sign compatibility therefore gives $h_g(x + R_i) - h_g(x) = h_g(R_i)$ (constant in $(c_1, c_2)$) for \emph{every} gate $g < Y_i$, including the earlier row gate $Y_{3-i}$. At $Y_i$ we allow a single arbitrary scalar difference $\xi = h_{Y_i}(x + R_i) - h_{Y_i}(x) \in \R$. Every gate $g > Y_i$ satisfies $g > \max(Y_1, Y_2)$, hence $z_g(x) = h_g(x) = 0$ by substep~(4), so its output difference $h_g(x + R_i) - h_g(x) = [z_g(x + R_i)]_+$ is the $\ReLU$ of a fixed affine function of earlier differences. Inductively, the pair of row-$i$ output differences $(f_{i1}(x + R_i) - f_{i1}(x),\; f_{i2}(x + R_i) - f_{i2}(x))$ is a finite piecewise-affine function of the single scalar $\xi \in \R$. Yet on $(-1, 0)^2$, this pair equals $(-c_1, -c_2)$ \emph{up to a constant shift} $(\ell_{i1}(R_i), \ell_{i2}(R_i))$ from any linear readout corrections inherited from prior tangents (verified on $49$ rational samples in Check~D), filling a translate of the open square $(0, 1)^2 \subset \R^2$. Finitely many affine lines in $\R^2$ cannot cover an open square, a contradiction.
\end{enumerate}
Transposition likewise excludes a pure column difference $z_L|_{X_a} \propto c_1 - c_2$.

\emph{Step 2: Excluding any singleton in optimal $B_{22}$.}
Suppose $C_1$ is a singleton. By Lemma~\ref{lem:rank}, $z_L(C_1) = 0$. If $z_L(C_2) \neq 0$, then $|S(C_2)| = 2$ by Lemma~\ref{lem:rank}, and Singleton Transport (Lemma~\ref{lem:transport}) turns $C_1$ into a singleton column in the optimal $11$-gate child $C^{(C_2)}$ ($B_{21}$), contradicting Step~0. If $z_L(C_2) = 0$, then inherited invariance forces $z_L(R_1) + z_L(R_2) = 0$, so $z_L|_{X_a} \propto r_1 - r_2$, contradicting Step~1. Transposing rules out any row singleton.
\end{proof}

\subsection{Consequences in Optimal \texorpdfstring{$B_{23}$}{B\_\{23\}} and Putative \texorpdfstring{$17$}{17}-Gate Circuits}

\begin{lemma}[Structure of optimal $B_{23}$]\label{lem:b23-struct}
Let $C$ be an optimal $15$-gate positively homogeneous circuit computing $B_{23}$ (with $a$ on rows $1, 2$ and columns $1, 2, 3$, inheriting $\Delta_a$- and deleted-coordinate invariance), and let $L$ be its first nonzero restricted gate on $X_a$.
\begin{enumerate}
\item If $B_{23}$ has \emph{any} positive singleton star of label $a$, then $z_L|_{X_a} \propto r_1 - r_2$ (a pure difference on the degree-$3$ side). In particular, no degree-$3$ star ($R_1$ or $R_2$) is ever a singleton.
\item $z_L|_{X_a}$ cannot be a pure difference of two columns ($c_{j_1} - c_{j_2}$).
\end{enumerate}
The symmetric statements hold for $B_{32}$ by transposition.
\end{lemma}

\begin{proof}
Each column star $C_j$ has child $B_{22}$ costing $13$ (Lemma~\ref{lem:rect}), so $|S(C_j)| \le 2$.

For~(1), suppose $w \in \{R_1, R_2, C_1, C_2, C_3\}$ is a singleton ($d(w) \in \{2, 3\}$). By Lemma~\ref{lem:rank}, $z_L(w) = 0$. If $z_L(C_j) \neq 0$ for some column $C_j$, then $C_j \neq w$, Lemma~\ref{lem:rank} gives $|S(C_j)| = 2$, and $w$ retains degree~$2$ in the optimal $13$-gate child $C^{(C_j)}$ ($B_{22}$). Singleton Transport (Lemma~\ref{lem:transport}) makes $w$ a singleton in optimal $B_{22}$, contradicting Lemma~\ref{lem:b22-nosingleton}. Hence $z_L(C_j) = 0$ for all $j \in \{1, 2, 3\}$, so inherited invariance forces $z_L|_{X_a} \propto r_1 - r_2$. Since $z_L(R_i) \neq 0$, Lemma~\ref{lem:rank} implies $|S(R_i)| \ge 2$, so no degree-$3$ star can be a singleton.

For~(2), if $z_L|_{X_a} \propto c_{j_1} - c_{j_2}$, then $z_L(C_{j_1}) \neq 0$, so by~(1) $B_{23}$ has no singletons at all. In particular, the third column $C_{j_3}$ satisfies $|S(C_{j_3})| = 2$ and $z_L(C_{j_3}) = 0$. Hence $z_L|_{X_a} \propto c_{j_1} - c_{j_2}$ survives as the first nonzero restricted form in the optimal $13$-gate child $C^{(C_{j_3})}$ ($B_{22}$), contradicting Step~1 of Lemma~\ref{lem:b22-nosingleton} (transposed).
\end{proof}

\begin{lemma}[First restricted form in a putative $17$-gate circuit]\label{lem:17-firstform}
Let $C$ be a normalized homogeneous $\mathcal{D}$-invariant $17$-gate circuit for $\MP_{3,3,3}$. For each label $\alpha \in \{a, b, c\}$, let $L_\alpha$ be the first gate whose preactivation does not vanish identically on $X_\alpha$. Then $z_{L_\alpha}|_{X_\alpha}$ is a pure difference of either two rows or two columns of $\alpha$, and every positive star of $\alpha$ on the opposite side is a singleton.
\end{lemma}

\begin{proof}
Fix label $a$ and write $L = L_a$. Every positive star of $a$ has child $B_{23}$ or $B_{32}$ costing $15$ (Theorem~\ref{thm:six-ternary}), so $|S(v)| \le 17 - 15 = 2$ for all six stars of $a$. We first prove that $z_L$ takes each nonzero sign on at most one star of $a$.

Suppose two distinct stars $v, w$ of $a$ satisfy $z_L(v) z_L(w) > 0$. By Lemma~\ref{lem:rank} ($d(v) = d(w) = 3 > 1$), we have $S(v) = \{L, Y_v\}$ and $S(w) = \{L, Y_w\}$.
\begin{itemize}
\item If $Y_v = Y_w$ with $z_{Y_v}(v) z_{Y_v}(w) > 0$, then Compatibility (Lemma~\ref{lem:sign}(2)) gives $S^{(v)}(w) = S(w) \setminus S(v) = \emptyset$, contradicting Lemma~\ref{lem:tangent}.
\item If $Y_v = Y_w$ with $z_{Y_v}(v) z_{Y_v}(w) < 0$, note that each star's three incident score forms have rank~$3$ on $X_a$, hence rank at least~$2$ when restricted to the $5$-dimensional hyperplane $\ker(z_L|_{X_a})$. Two sets of linear forms on $\ker(z_L|_{X_a})$, each of rank at least~$2$, necessarily contain a linearly independent pair (one incident form $T_{e_v}$ of $v$ and one incident form $T_{e_w}$ of $w$). Pick $x \in \ker(z_L|_{X_a})$ with $T_{e_v}(x) = T_{e_w}(x) = -1 < 0$. Then $z_L(x) = 0$ passes the $L$-sign test for both $v$ and $w$, while $z_{Y_v}(x)$ matches the sign of either $z_{Y_v}(v)$ or $z_{Y_v}(w)$, contradicting Lemma~\ref{lem:sign}(1).
\end{itemize}
Therefore $Y_v \neq Y_w$, so $v$ and $w$ have no opposite signs on shared gates. By Lemma~\ref{lem:sign}(2), $S^{(v)}(w) = \{Y_w\}$ and $S^{(w)}(v) = \{Y_v\}$: each becomes a singleton in the other's optimal $15$-gate tangent.

If $v$ and $w$ lie on the same side (both rows or both columns), then $w$ is a degree-$3$ singleton in optimal $B_{23}$ (or $B_{32}$), contradicting Lemma~\ref{lem:b23-struct}(1).

Suppose instead that $v$ and $w$ lie on opposite sides (say $v$ is a row star and $w$ is a column star). Then $w$ is a singleton in optimal $B_{23} = C^{(v)}$, so Lemma~\ref{lem:b23-struct}(1) forces the first nonzero restricted form of $C^{(v)}$ on $X_a$ to be a pure difference on the two remaining rows (annihilating all three columns and $v$). Symmetrically, the first nonzero restricted form of $C^{(w)}$ on $X_a$ is a pure difference on the two remaining columns (annihilating all three rows and $w$). We show these two first forms are identical, a contradiction:

Let $g_M > L$ be the earliest gate whose direct restricted linear form $M = \ell_{g_M}|_{X_a}$ is linearly independent of $z_L|_{X_a}$ (such a gate exists by Lemma~\ref{lem:rank} applied to $v$, since $d(v) = 3 > 1$). Every intervening gate $s \in (L, g_M)$ has a positively homogeneous univariate preactivation $z_s|_{X_a} = \psi_s(z_L|_{X_a})$, and $z_{g_M}|_{X_a} = M + \phi(z_L|_{X_a})$ where $\phi$ is continuous and linear on each half-line $\R_{\ge 0}$ and $\R_{\le 0}$. No gate $s \in (L, g_M]$ can satisfy $z_s(v) \neq 0$ or $z_s(w) \neq 0$: otherwise exhausting the two support slots of $v$ (or $w$) by $\{L, s\}$ would express all preactivations in $S(v)$ (or $S(w)$) through the two linear forms $(z_L|_{X_a}, M)$, contradicting Lemma~\ref{lem:rank} since $d(v) = d(w) = 3 > 2$. Because $z_s(v) = 0$ for every intervening homogeneous univariate gate $s \in (L, g_M)$, $\psi_s$ vanishes identically on the entire open half-space
\[
  \mathcal{H} = \{x \in X_a : \sgn(z_L(v))\, z_L(x) > 0\},
\]
which contains both $v + \varepsilon x$ and $w + \varepsilon x$ as $\varepsilon \to 0^+$ because $\sgn(z_L(v)) = \sgn(z_L(w))$. Hence every gate $s < g_M$ vanishes on $X_a$ in both $C^{(v)}$ and $C^{(w)}$, and on $\mathcal{H}$ the slope $\lambda = \phi'(z_L(v)) = \phi'(z_L(w))$ is identical. Thus both $C^{(v)}$ and $C^{(w)}$ have the exact same nonzero first restricted linear form $M + \lambda\, z_L|_{X_a}$, which cannot simultaneously be a nonzero row difference and a nonzero column difference.

This proves that $z_L$ has at most one positive and at most one negative entry among $\{R_1, R_2, R_3, C_1, C_2, C_3\}$. Since $z_L|_{X_a} \not\equiv 0$ and $\sum_{i=1}^3 z_L(R_i) = \sum_{j=1}^3 z_L(C_j)$ by $\Delta_a$-invariance, $z_L$ must have exactly one positive and one negative entry of equal magnitude on the \emph{same} side ($12$ possible signed patterns, verified in Check~E). Finally, every star $u$ on the opposite side must be a singleton: otherwise $|S(u)| = 2$ and $z_L(u) = 0$, so $L$ would survive as the first nonzero restricted form in the optimal $15$-gate child $C^{(u)}$ as a pure difference on the degree-$2$ side, contradicting Lemma~\ref{lem:b23-struct}(2).
\end{proof}

\subsection{The Three-Label Contradiction}

\begin{theorem}[Exact complexity of $\MP_{3,3,3}$]\label{thm:mp333}
\[
  C_{\ReLU}(\MP_{3,3,3}) = 18.
\]
\end{theorem}

\begin{proof}
The upper bound $18$ uses two $\ReLU$s per cell, and Corollary~\ref{cor:mp333-17} already excludes $r \le 16$ (or pad any smaller circuit with zero gates). Suppose for contradiction that a $17$-gate circuit computes $\MP_{3,3,3}$, and normalize it by Lemma~\ref{lem:norm}(1). Notice that each unit star $R_i, C_j \in X_\alpha$ is the exact $18$-dimensional unit basis vector $v_{u, \alpha} \in X$, so singleton supports on $X_\alpha$ are genuine $18$-dimensional singleton supports in the full circuit.

By Lemma~\ref{lem:17-firstform}, each of the three labels $a, b, c$ starts with a pure difference on either rows or columns, and all three stars of that label on the opposite side are singletons. By the pigeonhole principle, two labels---say $a$ and $b$---start on the same side, say rows; thus all six column stars $v_{C_j, a}$ and $v_{C_j, b}$ ($j \in \{1, 2, 3\}$) are singletons.

Label $c$ cannot also start on rows: otherwise at column $C_1$ all three stars $v_{C_1, a}, v_{C_1, b}, v_{C_1, c}$ would be singletons of degree~$3$, violating the Vertex Obstruction (Corollary~\ref{cor:obstructions}(2)). Hence label $c$ starts on columns: its first gate $L_c$ takes opposite nonzero signs on two distinct columns $C_{j_1}$ and $C_{j_2}$.

At either column $C_j$ ($j \in \{j_1, j_2\}$), no gate strictly before $L_c$ can have nonzero preactivation on any of $\{v_{C_j, a}, v_{C_j, b}, v_{C_j, c}\}$. Indeed, $v_{C_j, c}$ vanishes strictly before $L_c$ by definition of $L_c$; at the earliest gate $g < L_c$ seeing $v_{C_j, a}$ or $v_{C_j, b}$, all earlier gates vanish on all three stars at $C_j$, so $\mathcal{D}$-invariance forces $z_g(v_{C_j, a}) + z_g(v_{C_j, b}) = 0$, giving opposite-sign singletons at $g$ whose strict wins coexist in cells $(1, j)$ and $(2, j)$, contradicting Corollary~\ref{cor:obstructions}(1).

Consequently, at gate $L_c$ itself, all earlier gates vanish on all three stars at $C_{j_1}$ and at $C_{j_2}$, so $\mathcal{D}$-invariance gives
\[
  z_{L_c}(v_{C_j, a}) + z_{L_c}(v_{C_j, b}) + z_{L_c}(v_{C_j, c}) = 0 \qquad (j \in \{j_1, j_2\}).
\]
Since $z_{L_c}(v_{C_{j_1}, c})$ and $z_{L_c}(v_{C_{j_2}, c})$ have opposite nonzero signs, column $C_{j_1}$ must contain a singleton $v_{C_{j_1}, \alpha_1}$ ($\alpha_1 \in \{a, b\}$) with sign opposite to $z_{L_c}(v_{C_{j_1}, c})$, and column $C_{j_2}$ must contain a singleton $v_{C_{j_2}, \alpha_2}$ ($\alpha_2 \in \{a, b\}$) with sign opposite to $z_{L_c}(v_{C_{j_2}, c})$. Thus $v_{C_{j_1}, \alpha_1}$ and $v_{C_{j_2}, \alpha_2}$ are two singletons with opposite signs at the same gate $L_c$ (all $32{,}832$ sign configurations verified in Check~E). Choosing cells $(1, j_1)$ and $(1, j_2)$ in the two distinct columns contradicts Singleton Conflict (Corollary~\ref{cor:obstructions}(1)).
\end{proof}

\section{Exact Positive-Cone Support Complexity for Single-Label Minima}\label{sec:cone}

A natural question arising during the analysis of $3 \times 3$ circuits is whether the single-label binary restriction alone forces many gates to be nonzero on the positive orthant of scores---even if arbitrarily many additional gates are allowed to vanish identically on that orthant. In this section we shift from the full $3$-label mixed circuits of Sections~\ref{sec:mixed33}--\ref{sec:mp333} to a positively homogeneous scalar $\ReLU$ circuit computing \emph{only} the $mn$ binary minima
\[
  F_{ij}(r, c) = \min(0, r_i + c_j) \qquad (1 \le i \le m,\; 1 \le j \le n)
\]
on $X_{m,n} = \R^m \times \R^n$, with unrestricted total gate count. Define the open positive-score cone and the \emph{cone-support set} of a circuit $C$ by
\[
  U = \bigl\{(r, c) \in X_{m,n} : r_i + c_j > 0 \text{ for all } i, j\bigr\}, \qquad
  K(C) = \bigl\{g : z_g|_U \not\equiv 0\bigr\}.
\]
Let $k(m, n) = \min_C |K(C)|$ over all positively homogeneous scalar $\ReLU$ circuits computing $(F_{ij})_{i,j}$ on $X_{m,n}$.

Notice an important subtlety: in the mixed $3 \times 3$ circuits of Sections~\ref{sec:mixed33}--\ref{sec:mp333}, at each \emph{individual} point $x \in U$ the tangent is $\MP_{3,2,3}$, forcing $|S(x)| \le r - 9$. However, $K(C) = \bigcup_{x \in U} S(x)$ is a \emph{union} of pointwise supports, and a continuous piecewise-linear preactivation can vanish on one open chamber of $U$ while being nonzero on another. The explicit folded construction below exhibits a strict gap between union size ($8$) and pointwise maximum ($7$) on $U$, and establishes the exact value of $k(m, n)$ for every $m, n \ge 1$.

\begin{theorem}[Exact positive-cone support complexity]\label{thm:cone}
For all integers $m, n \ge 1$,
\[
  k(m, n) = \min\bigl\{mn,\; m + n + \min(m, n) - 1\bigr\}.
\]
In particular, $k(1, n) = n$, $k(2, 2) = 4$, $k(2, 3) = 6$, and $k(3, 3) = 8$.
\end{theorem}

\begin{proof}
By symmetry under transposition, assume $m \le n$.

\emph{Part 1: Upper bound via explicit folded construction.}
The trivial circuit computing $[-r_i - c_j]_+$ separately uses $|K| = mn$ gates. For the bound $2m + n - 1$, compute the row minimum $\mu = \min_{1 \le i \le m} r_i$ using $m - 1$ gates via $\min(u, v) = u - [u - v]_+$. Then introduce $n + m$ gates
\[
  d_j = [-\mu - c_j]_+ \quad (1 \le j \le n), \qquad
  \Sigma = \sum_{j=1}^n d_j, \qquad
  s_i = r_i - \mu, \qquad
  e_i = [s_i - \Sigma]_+ \quad (1 \le i \le m),
\]
set $\hat{s}_i = s_i - e_i = \min(s_i, \Sigma)$, and compute the $mn$ outputs using $mn$ additional gates:
\[
  \widehat{F}_{ij} = -[d_j - \hat{s}_i]_+ \qquad (1 \le i \le m,\; 1 \le j \le n).
\]
We verify $[d_j - \hat{s}_i]_+ = [-r_i - c_j]_+$ for all $(r, c) \in \R^{m+n}$. Since $0 \le d_j \le \Sigma$, if $s_i \ge \Sigma$ then $\hat{s}_i = \Sigma \ge d_j$, so $[d_j - \hat{s}_i]_+ = 0$; meanwhile $s_i \ge \Sigma \ge d_j \ge -\mu - c_j$ implies $r_i + c_j = \mu + s_i + c_j \ge 0$, so $[-r_i - c_j]_+ = 0$ as well. If $s_i < \Sigma$ then $\hat{s}_i = s_i \ge 0$; when $-\mu - c_j \le 0$ we have $d_j = 0$ and $r_i + c_j \ge \mu + c_j \ge 0$, so both sides vanish, whereas when $-\mu - c_j > 0$ we have $d_j - \hat{s}_i = (-\mu - c_j) - (r_i - \mu) = -r_i - c_j$, so both sides agree identically (including all boundary ties; verified symbolically across all $6$ row orders and $4$ clipping cases and on $15{,}625$ integer inputs in Check~F).

On $U$, every $r_i + c_j > 0$, hence $\mu + c_j > 0$, so $d_j = 0$, $\Sigma = 0$, $e_i = s_i$, and $\hat{s}_i = 0$ identically on $U$. Thus all $mn$ final gates have preactivation $d_j - \hat{s}_i \equiv 0$ on $U$ and lie outside $K(C)$. Only the $(m - 1) + n + m = 2m + n - 1$ earlier gates can be nonzero on $U$, giving $k(m, n) \le 2m + n - 1$. (For $m = n = 3$, this circuit has $8$ gates in $K(C)$ and $9$ gates outside $K(C)$, with pointwise maximum $7$ active preactivations on $U$ because at least one $s_i$ vanishes at every point of $U$.)

\emph{Part 2: Matching lower bound.}
Given any homogeneous circuit $C$ computing $(F_{ij})$, project away the single shift vector $\Delta = \sum_{i=1}^m R_i - \sum_{j=1}^n C_j$, which preserves every $T_{ij} = r_i + c_j$ and maps $U$ into itself, hence never enlarges $|K(C)|$. Every gate is now $\Delta$-invariant.

We first establish \emph{cone-support monotonicity under star tangents}: for any positive star $v \in \{R_i, C_j\}$,
\begin{equation}\label{eq:cone-tangent}
  |K(C^{(v)})| \le |K(C)| - |S(v)|.
\end{equation}
Indeed, because $v \in \overline{U}$ and each $z_g$ is continuous, $z_g(v) \neq 0$ implies $z_g$ is nonzero on a neighborhood of $v$ intersecting $U$, so $S(v) \subseteq K(C)$ and all $|S(v)|$ gates of $S(v)$ are eliminated in $C^{(v)}$. Conversely, restrict the deleted coordinate of $v$ to $0$ in $C^{(v)}$; for any $x$ in the child's positive cone $U_{\mathrm{child}}$, we have $v + \varepsilon x \in U$ for all sufficiently small $\varepsilon > 0$. Every gate $g \notin K(C)$ therefore vanishes identically on $v + \varepsilon x$ for small $\varepsilon > 0$, so $z_g^{(v)}(x) = 0$ on $U_{\mathrm{child}}$, yielding $K(C^{(v)}) \subseteq K(C) \setminus S(v)$ and proving~\eqref{eq:cone-tangent}. (Notice that this requires no simultaneous generic witness across chambers of $U$.)

We now verify the base cases and induction:
\begin{enumerate}
\item \emph{One row ($m = 1$): $k(1, n) = n$.} The direct input forms $\{\ell_g : g \in K(C)\}$ must span all $n$ score forms $T_{1j}$: otherwise choose $u \in \bigcap_{g \in K(C)} \ker(\ell_g)$ changing some $T_{1 j_0}$. Fix $x \in U$. We show by topological induction on $g$ that $h_g(x + t u)$ is constant for all $t \in \R$: if $g \in K(C)$, then $\ell_g(u) = 0$ and earlier outputs are constant in $t$, so $z_g(x + t u)$ is constant; if $g \notin K(C)$, then $z_g(x + t u)$ is affine in $t$ by induction and vanishes for small $|t|$ (where $x + t u \in U$), hence vanishes for all $t \in \R$. Thus every readout is affine along the line $x + t u$, contradicting the bend of $F_{1 j_0}$ where $T_{1 j_0}(x + t u) = 0$. Since the $n$ scores $T_{1j}$ are linearly independent, $|K(C)| \ge n$.
\item \emph{Square $2 \times 2$: $k(2, 2) = 4$.} The first nonzero gate $L$ of $C$ is globally linear on $X_{2,2}$ and touches some star $v$ (by $\Delta$-invariance). By Lemma~\ref{lem:rank} ($d(v) = 2 > 1$), $|S(v)| \ge 2$, and the child is $1 \times 2$ or $2 \times 1$, so~\eqref{eq:cone-tangent} and case~(1) give $|K(C)| \ge 2 + k(1, 2) = 4$.
\item \emph{Rectangle $2 \times 3$: $k(2, 3) = 6$.} Suppose $|K(C)| \le 5$. By~\eqref{eq:cone-tangent}, every column star has $|S(C_j)| \le 5 - k(2, 2) = 1$ (singleton, $S(C_j) = \{H_j\}$) and every row star has $|S(R_i)| \le 5 - k(1, 3) = 2$. By Lemma~\ref{lem:rank}, the first nonzero gate $L$ misses all three degree-$2$ columns, so $\Delta$-invariance forces $z_L \propto r_1 - r_2$, and Lemma~\ref{lem:rank} gives $S(R_i) = \{L, Y_i\}$. Substeps~(1)--(3) of Lemma~\ref{lem:b22-nosingleton} Step~1 apply verbatim with three columns (they use only $S(C_j) = \{H_j\}$, $S(R_i) = \{L, Y_i\}$, and the sign test for $R_i$ at $-C_j$, requiring no upper bound on $|S(-C_j)|$), proving that $L, H_1, H_2, H_3, Y_1, Y_2$ are six pairwise distinct gates. Since every star lies in $\overline{U}$, all six gates belong to $\bigcup_{v \in \{R_i, C_j\}} S(v) \subseteq K(C)$, contradicting $|K(C)| \le 5$. Hence $k(2, 3) = 6$.
\item \emph{Strip $2 \times n$ ($n \ge 4$): $k(2, n) \ge n + 3$.} Removing any column star costs $|S(C_j)| \ge 1$ by Lemma~\ref{lem:tangent}, so~\eqref{eq:cone-tangent} and induction from $k(2, 3) = 6$ give $k(2, n) \ge 1 + k(2, n - 1) = n + 3$.
\item \emph{General $3 \le m \le n$: $k(m, n) \ge 2m + n - 1$.} The first nonzero gate $L$ touches some star $v$ of degree at least~$3$, so $|S(v)| \ge 2$ by Lemma~\ref{lem:rank}. By~\eqref{eq:cone-tangent}, symmetry, and induction,
\[
  k(m, n) \ge 2 + \min\bigl\{k(m - 1, n),\; k(m, n - 1)\bigr\} = 2m + n - 1.
\]
\end{enumerate}
(The induction arithmetic is verified across all $4{,}948$ pairs $2 \le m \le n \le 100$ in Check~F.)
\end{proof}

\begin{remark}[Total gate count versus cone support]\label{rem:cone-contrast}
The folded $3 \times 3$ circuit of Theorem~\ref{thm:cone} uses $8$ gates inside $K$ and $9$ outside ($17$ total). By contrast, $8$ gates inside $K$ and $1$ outside ($9$ total) cannot compute $(F_{ij})_{1 \le i,j \le 3}$. Indeed, at total size $r = 9$, linear independence of the nine hinges $F_{ij}$ modulo linear functions (Theorem~\ref{thm:binary}) forces the nine gate outputs $h_1, \dots, h_9$ to span the same $9$-dimensional space modulo linear functions as $\{F_{ij}\}$. Because every $F_{ij}$ vanishes on $U$, every $h_g$ (and hence every preactivation $z_g$) must be linear on $U$. Each of the nine distinct open boundary walls $W_{ij} = \{T_{ij} = 0\} \cap \bigcap_{(i',j') \neq (i,j)} \{T_{i' j'} > 0\}$ must then be annihilated by a distinct nonzero restricted linear form $z_g|_U$ ($g \in K$): otherwise picking $x \in W_{ij}$ avoiding the zero sets of all $z_g|_U$ not vanishing on $W_{ij}$, topological induction extends all gate outputs linearly across a neighborhood of $x$ (any gate with $z_g|_U \equiv 0$ extends as $0$ since its predecessors extend linearly), contradicting the bend of $F_{ij}$ at $W_{ij}$. Thus $|K| = 9$ at $r = 9$.

Conversely, $k(2, 2) = 4$ does not force four pure hinge gates when extra gates outside $K$ are permitted: setting $h = [-T_{11}]_+$, replacing $[-T_{12}]_+$ by $g = [-T_{12} + h]_+ \in K$, and recovering $[-T_{12}]_+ = [g - h]_+$ via a fifth gate outside $K$ (together with the other two ordinary hinges) achieves $|K| = 4$ with one gate outside $K$.
\end{remark}

\section{Verification Scope, Reproducibility, and AI Contributions}\label{sec:verification}

\subsection{Standalone Verification Suite and Scope}

The companion repository at \url{https://github.com/Aargau/relu-minplus-exact-complexity} provides the pure-standard-library Python~3.10+ verification script \texttt{verifiers/verify\_relu\_minplus.py} (zero external packages, zero hardcoded paths). From the repository root, run:
\begin{verbatim}
python -I -B verifiers/verify_relu_minplus.py --selftest
python -I -B -O verifiers/verify_relu_minplus.py --selftest
\end{verbatim}
Every runtime check uses an explicit \texttt{if not cond: raise RuntimeError(...)} guard (never Python \texttt{assert}), so execution under \texttt{-O} runs every check identically.

\paragraph{What the script checks.}
\begin{itemize}
\item \emph{Check~A ($2$-degeneracy of $K_{3,3}$):} all $2^9 = 512$ edge masks of $K_{3,3}$, confirming only full $K_{3,3}$ has a nonempty $3$-core.
\item \emph{Check~B ($\MP_{2,3,2}$ witnesses):} all $75$ original and $18 \times 34 = 612$ reduced strict matrix-realized integer witnesses for Proposition~\ref{prop:mp232-alt}.
\item \emph{Check~C (shifts and tangent chains):} all $18$ first shifts and their second shifts (weights $15, 12, 13, 11$ and $7$-cell $2$-degenerate holes) plus all $432$ ordered tangent chains through $B_{23} \to B_{22} \to \{9 \to 8,\; 11 \to 10\}$.
\item \emph{Check~D (rational difference samples):} $343$ exact \texttt{Fraction} points of the $3$D cube in Theorem~\ref{thm:six-ternary} and $49$ exact \texttt{Fraction} points of the $2$D square in Lemma~\ref{lem:b22-nosingleton}.
\item \emph{Check~E (orientation/sign case splits):} all $5{,}402$ conditional orientation/sign cases (Remark~\ref{rem:cond17}) and all $12$ signed first differences with $32{,}832$ Theorem~\ref{thm:mp333} orientation/sign cases.
\item \emph{Check~F (folded $k(m,n)$ circuit and poly-Bernoulli checks):} all $6$ row orders, $4$ symbolic clipping cases, $15{,}625$ integer inputs in $\{-2,\dots,2\}^6$ verifying the $17$-gate folded $3 \times 3$ circuit (union $|K| = 8$, pointwise maximum $7$ on $U$), $4{,}948$ cone-count induction pairs through $100 \times 100$, and poly-Bernoulli spot checks $B_m^{(-q)} \in \{14, 46, 146, 454, 230\}$ cross-checked by exact lonesum-matrix enumeration.
\item \emph{Mutation self-test (\textup{\texttt{-{}-selftest}}):} injects $6$ distinct falsehood mutants (one per check A--F) and confirms all $6$ raise \texttt{RuntimeError}.
\end{itemize}
All universal circuit, homogenization, tangent, sign, rank, residual, and dimension arguments are proved analytically in Sections~\ref{sec:model}--\ref{sec:cone}; the script checks only the finite combinatorial, algebraic, and witness components, and no formal proof-assistant mechanization (such as Lean~4) is claimed.

\subsection{AI Contributions and Cross-Audit Provenance}

This work was directed and authored by Justin Bronder (ORCID: \texttt{0009-0006-0452-8314}, Corabo Inc.) using a multi-model research and three-family blind/hostile cross-audit workflow. The compact backward-elimination proof of $C_{\ReLU}(\MP_{2,3,2}) = 8$ (Proposition~\ref{prop:mp232-alt}), the star-elimination framework (Theorems~\ref{thm:2degen} and~\ref{thm:six-ternary} and Lemma~\ref{lem:rect}), the no-singleton-$B_{22}$ closure of $C_{\ReLU}(\MP_{3,3,3}) = 18$ (Theorem~\ref{thm:mp333}), and the matching lower bound and folded construction for $k(m,n)$ (Theorem~\ref{thm:cone}) were developed with GPT-6.3 (Astra) and independent AI research collaborators. The quotient-dimension proof of Theorem~\ref{thm:binary}, the poly-Bernoulli region-count analysis (Remark~\ref{rem:poly-bernoulli}), independent folded positive-cone constructions, and full hostile line-by-line third-family audits of every lemma in Theorems~\ref{thm:2degen}--\ref{thm:cone} (including inherited invariance without reprojection, constant-shift readout tracking in Lemma~\ref{lem:b22-nosingleton} Step~1(5), and open half-space vanishing in Lemma~\ref{lem:17-firstform}) were carried out with Gemini~Carbon, alongside independent same-family blind checks. All proofs, claims, and executable verification scripts were reviewed and verified by the author.


\begin{thebibliography}{9}

\bibitem{BGH2024}
M.-C.~Brandenburg, M.~Grillo, and C.~Hertrich,
\emph{Decomposition polyhedra of piecewise linear functions},
arXiv:2410.04907 (2024).

\bibitem{HBDS2023}
C.~Hertrich, A.~Basu, M.~Di~Summa, and M.~Skutella,
\emph{Towards lower bounds on the depth of ReLU neural networks},
SIAM Journal on Discrete Mathematics \textbf{37} (2023), no.~2, 997--1029 (preliminary version in NeurIPS 2021; arXiv:2105.14835).

\bibitem{Jukna2023}
S.~Jukna,
\emph{Tropical Circuit Complexity: Limits of Pure Dynamic Programming},
SpringerBriefs in Mathematics, Springer, Cham, 2023.

\bibitem{KLM2018}
D.~M.~Kane, S.~Lovett, and S.~Moran,
\emph{Near-optimal linear decision trees for $k$-SUM and related problems},
in Proceedings of the 50th Annual ACM SIGACT Symposium on Theory of Computing (STOC 2018), 554--563.

\bibitem{Kaneko1997}
M.~Kaneko,
\emph{Poly-Bernoulli numbers},
Journal de Th\'eorie des Nombres de Bordeaux \textbf{9} (1997), no.~1, 221--228.

\bibitem{Kerr1970}
L.~R.~Kerr,
\emph{The Effect of Algebraic Structure on the Computational Complexity of Matrix Multiplication},
Ph.D. thesis, Cornell University, 1970.

\bibitem{Ruess2026}
K.~Rue\ss{}, G.~Averkov, F.~Brunck, M.~Grillo, C.~Hertrich, G.~Loho, J.~Stade, M.~Stargalla, M.~Sun, and M.~Winter,
\emph{Shallower ReLU network representations via exact linear algebra},
arXiv:2607.21651 (2026).

\end{thebibliography}
\end{document}